\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in,top=0.95in,bottom=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern}
\usepackage{xurl}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={Sharp boundary influence and deterministic counting for signed ternary soft NAE},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Strong spatial mixing and approximate counting on signed hypergraphs},
  pdfkeywords={not-all-equal, hypergraph Ising model, strong spatial mixing, FPTAS}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\DeclareMathOperator{\atanh}{atanh}
\DeclareMathOperator{\dist}{dist}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\E}{\mathbb E}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Rnd}{\mathcal R}
\newcommand{\ac}{a_{\Delta}}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon~\nolinkurl{#1}}}
\title{Sharp boundary influence and deterministic counting\\for signed ternary soft NAE}
\author{Peiwei Wu and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 30, 2026}

\begin{document}
\maketitle
\begin{abstract}
A soft not-all-equal clause has weight \(a\in(0,1]\) when its three signed
literals agree and weight one otherwise. We determine the largest
variation of a spin marginal when two assignments agree at every
pinned site closer than \(r\) to that spin. We maximize over finite
signed instances with occurrence degree bounded by \(\Delta\ge3\),
allowing overlapping clauses, repeated triples and common pins next
to the query. For every positive integer \(r\), a finite unsigned
regular hypertree attains the maximum with opposite constant assignments
on its leaves. To account for dependence between the two remaining
literals of a deleted clause, we change the field at one literal and
bound the response at the scales generated by the tree.
At \(a_\Delta=(2\Delta-5)/(2\Delta-1)\) the influence decays
as \(r^{-1/4}\) for \(\Delta=3\) and \(r^{-1/2}\) for \(\Delta\ge4\), with
explicit leading constants. Below this threshold the influence stays
bounded away from zero. It decays exponentially for \(a_\Delta<a<1\)
and vanishes at \(a=1\). For fixed \(\Delta\) and fixed rational
\(a>a_\Delta\) we give a deterministic fully polynomial-time
approximation scheme for the pinned partition function.
\end{abstract}

\section{Introduction}

How much can the marginal of one spin change if two boundary assignments
agree everywhere near that spin? On a tree of triangles, iterating a
single function gives the root's response to an entire layer of plus
spins. On a hypergraph with cycles, the other two spins in a triangle
may still interact after we remove it. A nearby pin can alter that
interaction even when its value is the same in both assignments.
Nevertheless, the tree gives the exact worst-case response at every
distance.

\subsection{Model and results}

Let \(V\) be a finite set of variables with spins \(\sigma_v\in\{-1,+1\}\).
Each occurrence \(e\) in a list \(E\) has three distinct variables, with
a sign \(s_{ev}\in\{-1,+1\}\) at each incidence. The literal at \(v\)
is \(s_{ev}\sigma_v\). For \(0<a\le1\) define
\[
 f_a(l,y,z)=
 \begin{cases}
 a &\text{if } l=y=z,\\
 1 &\text{otherwise},
 \end{cases}
 \qquad
 Z^\tau=\sum_{\sigma:\,\sigma|_\Lambda=\tau}
       \prod_{e\in E} f_a\big((s_{ev}\sigma_v)_{v\in e}\big).
\]
Here \(\tau\) prescribes the spins on \(\Lambda\subseteq V\). Dividing
each weight in the sum by \(Z^\tau\) gives the law \(\mu^\tau\).
All pins are feasible. This is the signed soft NAE-3-SAT model.
Positive signs give the hypergraph Ising model with equal penalties
for the two monochromatic configurations.

Fix an integer \(\Delta\ge3\). Each variable occurs at most \(\Delta\)
times, counting multiplicities. The \emph{variable graph} joins two
variables if they share a triple. For two assignments \(\tau,\tau'\)
on the same set \(\Lambda\), let
\(S=\{w\in\Lambda:\tau_w\ne\tau'_w\}\). For \(r\ge1\) define
\[
 D_r=\sup\Big\{\|\mu_v^\tau-\mu_v^{\tau'}\|_{\TV}:
       v\notin\Lambda,\ \dist(v,S)\ge r\Big\},
\]
where \(\mu_v^\tau\) is the one-spin marginal. Distances are measured
in the original variable graph, with distance infinity if no path to
\(S\) exists. Thus common pins may be adjacent to \(v\). Initially take
the supremum over all finite \emph{linear} instances, meaning that two
different triples share at most one variable, and over all signs,
queries and pin assignments as above. We will also allow unrestricted
intersections and repeated triples.

Write
\[
 d=\Delta-1,\qquad u=\frac{1-a}{3+a},\qquad q=2du,\qquad
 K=\frac12\log(1/a),\qquad \ac=\frac{2\Delta-5}{2\Delta-1}.
\]
In particular \(q\le1\) exactly when \(a\ge\ac\). For extended real
fields use \(\tanh(\pm\infty)=\pm1\), and put
\begin{equation}\label{eq:map}
 \begin{aligned}
  g(h,j)&=\atanh\frac{u(\tanh h+\tanh j)}{1-u\tanh h\tanh j},
      & G(t)&=g(t,t),\\
  b_1&=K, & b_{r+1}&=G(d b_r).
 \end{aligned}
\end{equation}
The argument of \(\atanh\) has absolute value at most
\(2u/(1-u)=(1-a)/(1+a)<1\).

\begin{theorem}[Exact finite comparison]\label{thm:profile}
For every \(0<a\le1\) and every integer \(r\ge1\),
\begin{equation}\label{eq:profile}
 D_r=\tanh(\Delta b_r).
\end{equation}
The same maximum holds with arbitrary intersections and repeated triples.
It is attained by a depth-\(r\) incidence tree with positive signs,
\(\Delta\) forward triples at the root, \(d\) at every other internal
variable and two new children per triple. The two boundaries pin all
leaves to plus and all leaves to minus, respectively.
\end{theorem}

\begin{theorem}[Decay and nondecay]\label{thm:decay}
For \(\ac<a<1\) one has \(D_r\le\Delta Kq^{r-1}\) and
\(D_{r+1}/D_r\to q\). At \(a=1\) one has \(D_r=0\). At \(a=\ac\),
\begin{equation}\label{eq:critical}
 D_r\sim\frac{\Delta}{d}(p c r)^{-1/p},\qquad
 (p,c)=
 \begin{cases}
 (4,1/16) & d=2,\\[2pt]
 \big(2,(d-2)(2d+1)/(6d^2)\big) & d\ge3 .
 \end{cases}
\end{equation}
For \(0<a<\ac\) one has \(\inf_{r\ge1}D_r>0\), already on the linear
trees of Theorem~\ref{thm:profile}.
\end{theorem}

\begin{theorem}[Deterministic counting]\label{thm:count}
Fix \(\Delta\ge3\) and a rational \(a\in(\ac,1]\). Given a finite signed
instance of maximum occurrence degree at most \(\Delta\), arbitrary
pins \(\tau\) and a rational \(0<\eps<1\), a deterministic algorithm
returns \(\widehat Z\) with
\(\lvert\widehat Z-Z^\tau\rvert\le\eps Z^\tau\) in time polynomial in
the input length and \(1/\eps\). Intersections and repetitions are allowed.
\end{theorem}

The counting theorem gives a fully polynomial-time approximation scheme
(FPTAS) in the exponential-decay regime. Its polynomial may depend
on \(a\) and \(\Delta\). The spatial threshold by itself gives no
complexity lower bound below \(\ac\), and we leave counting at equality
open.

\subsection{The classical tree recursion and the forward degree}

For a single triple put \(J=\tfrac14\log a\). The identity
\[
 f_a(l,y,z)=\exp\!\big(J(1+ly+lz+yz)\big)
\]
identifies the unsigned incidence tree with the zero-field Ising model
on a triangular Husimi tree. The homogeneous iteration is classical.
With zero applied field, \(e^{4J}=a\) and \(\gamma=\Delta\),
the equations of Akheyan, Ananikian and
Dallakian~\cite[arXiv, eqs.~(2)--(3)]{aad} give the branch map and
root magnetization in terms of the branch ratio \(x\),
\[
 F(x)=\frac{a x^{2d}+2x^d+1}{x^{2d}+2x^d+a},
 \qquad m_{\rm root}(x)=\frac{x^\Delta-1}{x^\Delta+1}.
\]
Ananikian, Ghulghazaryan and Izmailian~\cite[arXiv, eqs.~(3)--(11)
and the discussion after (12)]{agi} obtain the same map with
\(J_3=h=0\), triangle weights proportional to \((a,1,1,a)\) and
their forward exponent \(\gamma=d\). They describe the
antiferromagnetic stability test at slope \(-1\). In the present
coordinates, direct substitution and differentiation give
\[
 \tfrac12\log F(e^{2t})=-G(dt),\qquad F(1)=1,\qquad
 F'(1)=-\frac{2d(1-a)}{3+a}=-q .
\]
The slope test thus predicts \(\ac\) for a homogeneous perturbation.
How much can a finite boundary change the root marginal when
the variable graph has cycles?

The same threshold parameter appears in a sampling problem.
Efthymiou~\cite[\S1.2.1, Theorem~3]{efthymiou} considers a sparse
random \(k\)-uniform hypergraph of mean degree \(D\) at zero field.
With high probability over the input, the algorithm produces an
approximate sample. The monochromatic penalty is \(e^\beta\). When
\(D(k-1)>2^{k-1}-1\), the open interval of penalties in that theorem
has lower endpoint
\[
 e^{\beta_{\rm Ising}(D,k)}
   =\frac{D(k-1)+1-2^{k-1}}{D(k-1)+1}.
\]
On a regular hypertree a nonroot variable has used one incidence
to reach its parent. Substituting the \emph{forward degree}
\(D=d=\Delta-1\) and \(k=3\) therefore gives
\[
 e^{\beta_{\rm Ising}(\Delta-1,3)}
   =\frac{2(\Delta-1)+1-4}{2(\Delta-1)+1}
   =\frac{2\Delta-5}{2\Delta-1}=\ac .
\]
For example, \(\Delta=3\) corresponds to \(D=2\) and penalty \(1/5\).
This substitution compares the two parameters. The sampling guarantee
concerns random inputs, whereas our comparison holds for every finite
instance. In the full paper~\cite[\S2, before Theorem~2.1]{efthymiou},
Efthymiou asks how this parameter relates to hypertree uniqueness for
\(k>2\). For triples the finite comparison also settles this question.

\begin{corollary}\label{cor:gibbs}
On the infinite regular ternary hypertree of variable degree \(\Delta\)
with positive incidence signs and no external field, the Gibbs measure
is unique if and only if \(a\ge\ac\).
\end{corollary}

Theorem~\ref{thm:profile} identifies a finite tree that maximizes
the response at each radius, even when we allow arbitrary signs and
common pins. The exact maximum gives the leading constants at
criticality and a uniform lower bound below the threshold.
Theorem~\ref{thm:count} gives a deterministic FPTAS for each fixed
\(\Delta\) and fixed rational \(a\in(\ac,1]\).

\subsection{Why the two children require a joint law}

Consider the three positive triples
\[
 (x_1,x_2,y_0),\qquad (x_2,x_3,y_1),\qquad (x_3,x_1,y_2).
\]
After deleting the first triple, we pin \(y_1=y_2=+1\) and set \(a=1/5\).
In \(+,-\) order, summing over \(x_3\) gives the weight matrix for
\((x_1,x_2)\) up to a common factor,
\[
 \begin{pmatrix}1+a^2&1+a\\1+a&2\end{pmatrix}
  =\frac1{25}\begin{pmatrix}26&30\\30&50\end{pmatrix}.
\]
The integer matrix has determinant \(400\). Its two rows therefore
give different conditional laws for the second spin, even after
we have removed the common clause.

Splitting a variable into its occurrences as in Nair and
Tetali~\cite[\S2.4]{nairtetali} leaves just such a joint law in each
term. Lu, Yang and Zhang~\cite[full paper, Appendix~D, Lemma~10]{lyz}
evaluate the two conditional branches for hypergraph Ising weights.
In Section~\ref{sec:tilt} we account for both branches by changing the
field at the first literal before evaluating the second. The required
field strength equals the message we want to bound.

Deleting the clause frees one incidence at each of its variables,
making room for the field. Section~\ref{sec:modulus} bounds the
variation of the two-input function at the scales generated by the
tree. In Section~\ref{sec:compare} we first limit the change in the
field and then restore the excess. Section~\ref{sec:limits} derives
the decay rates and the uniqueness criterion. For counting, the
algorithm in Section~\ref{sec:count} estimates the field one level
earlier.

\subsection{Comparison with counting and mixing results}

Lu, Yang and Zhang~\cite[Theorem~2 and \S1.3]{lyz} give an Ising FPTAS
for hypergraphs with edges of arbitrary size. They point out that
their recursion can shrink a large edge to a pair, losing the advantage
of a lower bound on edge size. For unsigned clauses with equal
penalties their sufficient bound is
\[
 a\ge 1-\frac{2}{2e^{-1/2}\Delta+3}>
 1-\frac{2}{\Delta-1/2}=\ac .
\]
Our reduction to a single tilted marginal uses the fact that each
clause has three literals and the two penalties agree.

A simple cubic graph gives a useful special case. Each edge carries a
spin, and the three edges at each vertex form one unsigned triple.
The pair expansion gives the antiferromagnetic Ising model on the line
graph, up to a constant. Dyer, Heinrich, Jerrum and
M\"uller~\cite[arXiv, Theorem~1]{dhjm} give a randomized approximation
scheme on line graphs. Bencs, Csikv\'ari and Regts~\cite[Corollary~3]{bcr}
give a deterministic scheme when the underlying graph has bounded
degree. In their notation the cut weight is \(1/\sqrt a\) and the
activity is one. Shao and Shi~\cite[Theorem~29]{ssline} prove strong
spatial mixing for bounded-degree line graphs with a fixed
antiferromagnetic interaction and positive activity.

Each spin in the cubic construction occurs twice. Three otherwise
disjoint triples meeting at one spin already induce a claw on that
spin and one neighbor from each triple. A line graph cannot contain
such a claw, since the neighbors of an edge lie in the two cliques
at its endpoints.

For a linear unsigned instance the graph degree can reach \(2\Delta\).
After normalization each pair in a triangle has equal-spin weight
\(\sqrt a\). For rational edge weights the zero-field FPTAS of
Shi~\cite[Theorem~1]{criticalgraph} applies on a closed interval with
lower endpoint \((\Delta-1)/\Delta\) at this degree. Even before
accounting for fields created by pins, this leaves a gap, since
\[
 \left(\frac{\Delta-1}{\Delta}\right)^2-\ac
   =\frac{4\Delta-1}{\Delta^2(2\Delta-1)}>0.
\]
For instance, \(\Delta=3\) and \(a=1/4\) give weight \(1/2\) and
endpoint \(2/3\). For \(a<1\), the three coupling signs
\(-s_{ei}s_{ej}\) on the pairs \(ij\) of a single triangle have product
\(-1\). Reversing a spin flips two signs and preserves the product.
Thus no choice of spin reversals makes all three couplings
ferromagnetic, as required for the edge-deletion and counting results
of Shi and Shao~\cite[Theorems~3.1 and 5.1]{ferro}.

Finally, in a Boolean Holant representation one assigns a spin to each
incidence and enforces equality at every variable. For a variable of
degree \(m\ge2\), equality has support \(\{0,m\}\) in Hamming weight.
The definition of log-concavity in Shao and
Shi~\cite[\S5.2, Theorem~5.6]{coupling} requires interval support.
The equality constraint fails this condition even when all signs are
positive and the clause weights \((a,1,1,a)\) are log-concave.
Their Potts result~\cite[Theorem~1.1]{coupling} requires at least
\(11/6\) times the graph degree bound in colors. These observations
concern the direct representations above. Our proofs are self-contained.

\section{Deletion and a change of field}\label{sec:tilt}

Intermediate instances may have constants \(+1,-1\) as entries of
triples and unary factors \(\exp(t\sigma_v)\), called fields of
strength \(t\in\mathbb R\). For a free literal \(Y\) under a law \(P\)
write
\[
 H_P(Y)=\frac12\log\frac{P(Y=+1)}{P(Y=-1)} .
\]
Then \(\E_P Y=\tanh H_P(Y)\) and \(H_P(-Y)=-H_P(Y)\). Free spin
odds are positive and finite. A constant or pinned literal has the
corresponding infinite field. We omit \(P\) when the law is clear.

\subsection{The exact contribution of an occurrence}

Let \(Y,Z\) be the remaining entries of a deleted triple and let \(P\)
be the law with that triple absent. Define the message
\begin{equation}\label{eq:message}
 M(P;Y,Z)=\frac12\log
   \frac{\E_P f_a(-1,Y,Z)}{\E_P f_a(+1,Y,Z)} .
\end{equation}
Each expectation is in \([a,1]\), so \(|M|\le K\). Write
\(p=P(Y=+1)\) and \mbox{\(r_\pm=P(Z=+1\mid Y=\pm1)\)}.
Conditioning on \(Y\) as in \cite[full paper, Lemma~10]{lyz} gives
\[
 e^{-2M}
  =\frac{1-(1-a)P(Y=Z=+1)}{1-(1-a)P(Y=Z=-1)}
  =\frac{1-(1-a)p r_+}{1-(1-a)(1-p)(1-r_-)}.
\]
Products on null branches denote the corresponding zero joint masses.
The two conditional probabilities need not agree. Replacing them by
the unconditional marginal of \(Z\) can therefore change the ratio.

For a free variable \(v\), order the incident occurrences
\(e_1,\ldots,e_m\). To form \(P_i\), delete \(e_i\) and remove \(v\)
and its fields. In the other occurrences replace the spin of \(v\) by
\(+1\) for indices less than \(i\) and by \(-1\) for indices greater
than \(i\), retaining its incidence signs. We keep all other variables,
including isolated ones. For the remaining entries \(Y_i,Z_i\) of
\(e_i\) the split gives
\begin{equation}\label{eq:split}
 H(\sigma_v)=\sum_{t\ \mathrm{at}\ v} t
            -\sum_{i=1}^m s_{e_i v}M(P_i;Y_i,Z_i).
\end{equation}
Indeed, let \(W_i\) be the sum over the other spins with the first
\(i\) occurrences of \(\sigma_v\) set to plus and the rest to minus,
omitting its fields. In \(W_i/W_{i-1}\) the two sums have the same
base measure \(P_i\). Their ratio is
\(\E_{P_i} f_a(s_{e_i v},Y_i,Z_i)/
  \E_{P_i} f_a(-s_{e_i v},Y_i,Z_i)\).
The order of the expectations in the message accounts for the minus
sign. The ratios telescope to \(W_m/W_0\). Taking half the logarithm
and restoring the unary contributions proves \eqref{eq:split}.
Every other spin retains a single shared value in all its occurrences,
including those on repeated triples.

\subsection{One tilted marginal suffices}

For real \(t\), let \(P_t\) have density \(\exp(tY)/\E_P\exp(tY)\)
with respect to \(P\). A field on \(Y=s_y\sigma_y\) has strength
\(s_y t\) at its underlying spin. A tilt on a fixed literal cancels
in the normalization.

\begin{lemma}[One-field identity]\label{lem:field}
For \(M=M(P;Y,Z)\),
\begin{equation}\label{eq:tilt}
 M=g\big(H_P(Y),H_{P_M}(Z)\big).
\end{equation}
If \(Z\) is free, \(t\mapsto H_{P_t}(Z)\) is \(1\)-Lipschitz.
A fixed \(Z\) is unchanged.
\end{lemma}

\begin{proof}
The sum \(ly+lz+yz\) equals \(3\) on constant triples and \(-1\)
otherwise. Thus
\[
 f_a(l,y,z)=\frac{3+a}{4}\big(1-u(ly+lz+yz)\big).
\]
Write \(x=\E_P Y\), \(z=\E_P Z\), \(w=\E_P(YZ)\). Taking the
difference over the sum of the expectations in \eqref{eq:message},
and then using \(e^{MY}=\cosh M(1+Y\tanh M)\), gives
\[
 s=\tanh M=\frac{u(x+z)}{1-uw},
 \qquad z_*=\E_{P_M}Z=\frac{z+s w}{1+s x}.
\]
The unknown joint moment cancels because
\[
 s=u(x+z+s w)=u\big(x+(1+s x)z_*\big),
 \qquad s=\frac{u(x+z_*)}{1-u xz_*}.
\]
All divisions are valid since \(0\le u<1/3\), \(|s|<1\) and the
moments have absolute value at most one. This proves \eqref{eq:tilt}
even for degenerate laws. For a free \(Z\), differentiating the two
restricted partition sums yields
\[
 \frac{d}{dt}H_{P_t}(Z)
  =\tfrac12\big(\E_{P_t}[Y\mid Z=+1]-\E_{P_t}[Y\mid Z=-1]\big)
  \in[-1,1].\qedhere
\]
\end{proof}

In the three-triple example of the introduction,
\(x=z=-3/17\) and \(w=2/17\). The exact value of \(s\) is \(-1/11\).
Replacing \(w\) by \(xz\) gives \(-102/1147\). The tilt changes the
relative weights of the two rows while preserving the conditional law
within each row. It multiplies the positive row by \(e^{2M}=5/6\)
relative to the negative row, giving \(z_*=-7/38\) and recovering
\(-1/11\). Thus dependence enters through the second marginal.
The field of strength \(+M\) on the first literal is already defined
by \eqref{eq:message}. Its existence requires no fixed-point argument.

\section{The sharp oscillation at tree widths}\label{sec:modulus}

From now on in the comparison proof let \(0<a<1\). At \(a=1\)
all factors are constant and \eqref{eq:profile} is immediate. Put
\[
 k=\frac{2u}{1-u}=\frac{1-a}{1+a}\in(0,1),\qquad
 B=\frac{1+u}{1-u}=1+k .
\]
Here \(k\) is a function of the penalty. All clauses have arity three.
For inputs of \(g\) we compare an infinite coordinate only to the same
infinity and count its displacement as zero.

The derivative at the symmetric point describes infinitesimal changes.
For the finite comparison we need the largest difference between two
outputs when each input moves by at most \(L\). At the widths generated
by the tree, two opposite points on the diagonal attain this maximum.
At other widths the same pair can fail to be optimal.

\begin{lemma}[Finite oscillation]\label{lem:modulus}
Suppose \(L\ge0\) satisfies
\begin{subequations}\label{eq:osc}
\begin{equation}\label{eq:scale}
 (1-k)(\cosh L-1)\ge 3k-2 .
\end{equation}
Then
\begin{equation}\label{eq:oscillation}
 \max\{|h-h'|,|j-j'|\}\le L
 \quad\Longrightarrow\quad
 |g(h,j)-g(h',j')|\le 2G(L/2).
\end{equation}
\end{subequations}
Equality is attained by \((-L/2,-L/2)\) and \((L/2,L/2)\).
If \(u\le1/4\), condition \eqref{eq:scale} is automatic and
\(2G(L/2)\le 2uL\), strictly for \(L>0\).
\end{lemma}

\begin{proof}
Put \(x=\tanh h\), \(y=\tanh j\). Differentiating the inner ratio
in \(x\) gives \(u(1+u y^2)/(1-u xy)^2>0\). The other derivative is
positive by symmetry. We may label the points so that the primed
output is at least as large as the unprimed one. Since \(h'\le h+L\)
and \(j'\le j+L\), it suffices to bound
\(g(h+L,j+L)-g(h,j)\), even if one coordinate decreased.
We first consider finite inputs and \(L>0\).

Multiplying numerator and denominator by \(\cosh h\cosh j\) gives
\[
 \tanh g(h,j)=
 \frac{k\sinh(h+j)}{\cosh(h+j)+B\cosh(h-j)} .
\]
The simultaneous translation preserves \(h-j\). Set
\[
 s=h+j+L,\qquad X=\cosh s,\quad C=B\cosh(h-j),\quad W=\cosh L.
\]
The two sums of the inputs are \(s+L\) and \(s-L\). By the difference
formula,
\[
 \tanh\big(g(h+L,j+L)-g(h,j)\big)=\frac{2k\sinh L\,(W+CX)}{D},
\]
where
\[
 \begin{aligned}
 D&=(\cosh(s+L)+C)(\cosh(s-L)+C)
       -k^2\sinh(s+L)\sinh(s-L)\\
  &=(1-k^2)X^2+(1+k^2)W^2-1+2CXW+C^2 .
 \end{aligned}
\]
In the numerator the cross terms give
\(k(\sinh(2L)+2CX\sinh L)\). The denominator is positive since
both single-point denominators are positive and the product of the
two hyperbolic tangents is less than one.

Centering the two points on the diagonal minimizes both \(X\) and \(C\).
Increasing either also increases the numerator, so we compare the full
quotients over \(X\ge1\), \(C\ge B\). At \(X=1,C=B\)
the denominator is \(D_0=(W+B)^2+k^2(W^2-1)\). To compare with this
value, write \(R=X-1\), \(S=C-B\), \(U=CX-B\). Subtracting at the
center gives
\[
 D-D_0=(1-k^2)(X^2-1)+C^2-B^2+2WU .
\]
The first two terms on the right admit the decomposition
\[
 (1-k^2)(X^2-1)+C^2-B^2-2(1-k)U
   =4kS+\big(S-(1-k)R\big)^2+2k(1-k)R^2 .
\]
After cross multiplication, the difference that must be nonnegative is
\[
 \begin{aligned}
 &(W+B)D-(W+CX)D_0\\
 &\quad=(W+B)\big[4kS+\big(S-(1-k)R\big)^2+2k(1-k)R^2\big]
         +\Theta U,\\
 \Theta&=2(W+B)(W+1-k)-D_0\\
       &=(1-k)(W-1)\big((1+k)(W+1)+2\big)+(2-3k)(2+k).
 \end{aligned}
\]
If \(k\le2/3\), each term in the last expression is nonnegative.
Otherwise \eqref{eq:scale} and \((1+k)(W+1)+2\ge2(2+k)\) give
\(\Theta\ge(3k-2)(2+k)>0\). As \(R,S,U\ge0\), the quotient is maximal
at \(X=1,C=B\), realized by \(h=j=-L/2\). Oddness under simultaneous
reversal now gives \eqref{eq:oscillation} with equality there.
Common infinite inputs follow by limits. The case \(L=0\) is immediate.

For the last assertion, let \(m=\tanh t\) and
\(A=(1-u m^2)^2-4u^2m^2>0\). Direct differentiation gives
\begin{equation}\label{eq:gap}
 \begin{aligned}
 G'(t)&=\frac{2u(1-m^2)(1+u m^2)}{A},\\
 2u-G'(t)&=\frac{2u(1+u)\big((1-4u)m^2+u m^4\big)}{A}.
 \end{aligned}
\end{equation}
The condition \(u\le1/4\) is equivalent to \(k\le2/3\). In that case
the gap is positive for \(t\ne0\), even when the quadratic term
vanishes. Integrating from zero to \(L/2\) proves the assertion.
\end{proof}

For example, if \(a=1/9\) and \(L=\log(3/2)\), the diagonal translation
from zero gives
\[
 e^{2(G(L)-G(0))}=\frac{1393}{873}>
 \frac{37249}{23409}=e^{4G(L/2)} .
\]
Thus the centered bound can fail at small widths. The next lemma
shows that the tree widths satisfy the hypothesis of
Lemma~\ref{lem:modulus}. Later, when restoring a single field, we may
need an arbitrarily small displacement. For that step a bound in just
one coordinate suffices.

\begin{lemma}[Tree widths and a single moving input]\label{lem:widths}
The sequence \((b_r)_{r\ge1}\) is positive and nonincreasing. Every
\(L=2d b_r\) satisfies \eqref{eq:scale}. At any width, with one input
fixed, \(g\) is \((1-a)\)-Lipschitz in the other input.
\end{lemma}

\begin{proof}
Since \(G(+\infty)=\atanh k=K\), we have \(0<b_2\le b_1\).
Monotonicity propagates both inequalities. Only \(k>2/3\) requires a
width check. In this case define \(h_0>0\) by
\[
 z=\cosh h_0=\sqrt{\frac{k}{2(1-k)}}>1.
\]
We claim that \(2G(h_0)>h_0\). Indeed,
\[
 \tanh G(h_0)=\frac{2kz\sinh h_0}{2z^2+k},
 \qquad \tanh(h_0/2)=\frac{\sinh h_0}{z+1}.
\]
Canceling \(\sinh h_0\), the difference of the cross products is
\[
 2kz(z+1)-(2z^2+k)=2k(z-1)+k-2(1-k)z^2=2k(z-1)>0 .
\]
As \(d\ge2\), we have \(d b_1=dG(+\infty)\ge dG(h_0)\ge h_0\).
The map \(t\mapsto dG(t)\) preserves \([h_0,\infty)\), so \(d b_r\ge h_0\)
for all \(r\). It follows that
\[
 (1-k)(\cosh(2d b_r)-1)\ge2(1-k)(z^2-1)=3k-2 .
\]

For the single-input estimate, represent the numerical function
\(g(h,j)\) by \eqref{eq:message} for a product law \(\pi\) on \(Y,Z\)
with half log odds \(h,j\). This representation follows by setting
\(w=xz\) in the moment formula. Let \(\nu_\pm\) be \(\pi\) reweighted by
\(f_a(\pm1,Y,Z)\) and normalized. At finite \(j\),
\[
 \partial_j g(h,j)=\tfrac12\big(\E_{\nu_-}Z-\E_{\nu_+}Z\big).
\]
Both laws dominate \(a\pi\), since each weight is at least \(a\) and
each normalizing expectation is at most one. Once the common measure
is subtracted, each remaining measure has mass \(1-a\). The absolute
derivative is therefore at most \(1-a\), even for a fixed infinite
\(h\). Symmetry gives the other estimate.
\end{proof}

\section{Comparison with arbitrary common pins}\label{sec:compare}

\subsection{Counting incidences and fields}

A deletion in \eqref{eq:split} makes room for the tilt in
\eqref{eq:tilt}. To keep track of this fact, write \(n(v)\) for the
number of fields at \(v\), counting them separately even if they act on
the same spin. Let \(c(v)=n(v)+\deg(v)\), where \(\deg(v)\) counts
the remaining triple occurrences at \(v\). For a pair query
\((P;Y,Z)\) we require
\begin{equation}\label{eq:budget}
 c(v)\le\Delta\quad\text{for all }v,\qquad
 c(v)\le d\quad\text{at each variable underlying }Y,Z .
\end{equation}
We call such a pair admissible. Its variable entries have distinct
underlying variables when both are present. Constant entries require
no reservation.

Suppose only the first bound holds before splitting at \(v\).
Removing \(e_i\) frees one incidence at each of its other variables.
Replacing \(v\) by constants elsewhere preserves the counts at all
remaining variables in those triples. Thus each pair in
\eqref{eq:split} satisfies \eqref{eq:budget}. Adding one field at \(Y\)
now leaves the global bound intact and still gives \(c(z)\le d\) at
the variable \(z\) of \(Z\). The next query in the tilted instance is
a \emph{variable} query at \(Z\), so we need the stronger bound only
there. Its own split will produce admissible pairs again. This
accounting uses no disjointness between different triples.

\subsection{Controlling the unknown field}

Let \(\eta_r=2b_r\). Compare two instances with the same triples,
signs, constants, pin set and field locations, matching individual
fields at each site. Pin values and field strengths may differ.
Distances in this argument are measured to the differing pins in the
current variable graph. A constant has distance infinity. Deletion
and substitution of a common constant cannot shorten paths between
the remaining variables.

\begin{lemma}[Message comparison]\label{lem:pair}
Consider the same ordered admissible pair \(Y,Z\) in the two instances.
If both entries have distance at least \(r-1\) and, for \(r\ge2\),
each matched field differs by at most \(\eta_{r-1}\), then the
messages differ by at most \(\eta_r\). At \(r=1\) there is no
restriction on field differences.
\end{lemma}

\begin{proof}
The base case follows from \(|M|\le K=\eta_1/2\). Assume \(r\ge2\)
and the assertion at \(r-1\). Write \(A=\eta_{r-1}\).

\emph{Variable estimate.}
Consider any comparison with the global count bound, matched field
differences at most \(A\), and a queried variable \(v\) with
\(c(v)\le d\) and distance at least \(r-1\). If \(v\) is free, its
half log odds differ by at most \(c(v)A\le dA\). Indeed, apply
\eqref{eq:split} with the same order in both copies. Every new entry
was a neighbor of \(v\) or a constant and now has distance at least
\(r-2\). All replacement constants agree, and removing a free spin
removes no differing pin. Each pair is admissible. For \(r=2\)
the base case permits the entry itself to be a differing pin. For
\(r>2\) the inherited fields obey \(A\le\eta_{r-2}\) by
Lemma~\ref{lem:widths}. By induction each message changes by at most
\(A\), and each field at \(v\) changes by at most \(A\) as well.
Changing a literal sign preserves this bound.
If the queried entry is fixed, its two values agree by the distance
condition.

\emph{Truncating the tilt.}
Let the actual messages be \(M_1,M_2\), and set
\(\delta=|M_1-M_2|\). The first inputs in \eqref{eq:tilt} differ by
at most \(dA\) by the variable estimate. Applying the same estimate
to the second inputs with the actual tilts would already require
\(\delta\le A\). To apply induction without this assumption, we leave
the first tilt at \(M_1\) and temporarily clip the second to
\[
 t_2=M_1+\sgn(M_2-M_1)\min\{\delta,A\}.
\]
The new fields at \(Y\) now differ by at most \(A\), even after we
apply the literal sign. By \eqref{eq:budget} the variable estimate at
\(Z\) gives a displacement of at most \(dA\). A fixed \(Y\) needs no
tilt. Neither tilt changes the variable graph.

The width \(L=dA=2d b_{r-1}\) satisfies \eqref{eq:scale} by
Lemma~\ref{lem:widths}. Lemma~\ref{lem:modulus} bounds the difference
between these two outputs by \(2G(dA/2)=\eta_r\).
Restoring the true tilt \(M_2\) affects only the second input of
\(g\), since the first uses the untilted law. By Lemma~\ref{lem:field}
the displacement is at most \(|M_2-t_2|=(\delta-A)_+\).
The single-input estimate of Lemma~\ref{lem:widths} applies at any
residual width. Thus restoring the field transmits at most a fraction
\(1-a\) of the excess, giving
\begin{equation}\label{eq:clip}
 \delta\le\eta_r+(1-a)(\delta-A)_+ .
\end{equation}
If \(\delta>A\), the nonincreasing widths give
\(a(\delta-A)\le\eta_r-A\le0\), contradicting positivity of the penalty.
The excess therefore vanishes, and \eqref{eq:clip} gives
\(\delta\le\eta_r\).
\end{proof}

\subsection{The root and the extremizing tree}

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
At the original free root there are no added fields and at most
\(\Delta\) occurrences. In \eqref{eq:split} both entries of every
pair have distance at least \(r-1\). By Lemma~\ref{lem:pair}, the
two root half log odds \(h,h'\) satisfy
\(|h-h'|\le\Delta\eta_r\). For spins with these half log odds the
total variation distance equals
\[
 \frac{|\tanh h-\tanh h'|}{2}
 =\frac{\sinh|h-h'|}{\cosh(h+h')+\cosh(h-h')}
 \le\tanh\!\left(\frac{|h-h'|}{2}\right).
\]
This proves \(D_r\le\tanh(\Delta b_r)\) even with arbitrary
intersections and repetitions.

For the reverse inequality, consider the finite tree in
Theorem~\ref{thm:profile}. Its incidence graph is a tree, and its
variable graph consists of triangles. Sibling edges preserve the
level, and every other edge changes it by one. All leaves are
therefore at distance exactly \(r\). Under either constant leaf
assignment, removing a parent factor separates its two children,
so a tilt on one leaves the other unchanged. Two
children with common field \(h\) send \(G(h)\), contributing
\(-G(h)\) at their parent. The first absolute message is
\(G(+\infty)=K\). Fields alternate in sign from layer to layer,
and each internal nonroot spin combines \(d\) equal contributions.
Thus \eqref{eq:map} gives absolute message \(b_r\) at the top.
All \(\Delta\) contributions at the root have the same sign, so their
magnitudes add. Reversing all leaf spins gives opposite root fields
of magnitude \(\Delta b_r\), attaining equality in the total variation
bound. The tree is linear, which proves both assertions.
\end{proof}

\section{Threshold behavior and hypertree uniqueness}\label{sec:limits}

\begin{proof}[Proof of Theorem~\ref{thm:decay}]
The case \(a=1\) is immediate. For \(0<q\le1\) we have
\(u\le1/(2d)\le1/4\). Integrating \eqref{eq:gap} gives
\(b_{r+1}<q b_r\) whenever \(b_r>0\). For \(q<1\), iteration and
\eqref{eq:profile} give \(D_r\le\Delta Kq^{r-1}\). In this range
\(b_r\to0\) through positive values. The derivatives \(G'(0)=2u\)
and \(\tanh'(0)=1\) then give \(D_{r+1}/D_r\to q\).

To analyze the critical and nondecaying regimes, set \(m_0=1\) and
\(m_r=\tanh(d b_r)\) for \(r\ge1\). Then
\begin{equation}\label{eq:iteration}
 \begin{aligned}
 m_{r+1}&=T(m_r),&
 T(m)&=\tanh\!\left(d\,\atanh\frac{2um}{1-u m^2}\right),\\
 D_r&=\tanh\!\left(\frac{\Delta}{d}\atanh m_r\right)
      &&(r\ge1).
 \end{aligned}
\end{equation}
The first recurrence starts at \(r=0\) since \(T(1)=\tanh(dK)\).
The inner ratio has derivative \(2u(1+u m^2)/(1-u m^2)^2>0\)
and maximum \(2u/(1-u)<1\) on \([0,1]\).

\emph{Criticality.}
When \(q=1\), a positive limit of \(b_r\) would be a fixed point
contradicting the strict inequality \(G(dt)<t\) for \(t>0\).
Thus \(m_r\downarrow0\). Now \(2um/(1-u m^2)=m/(d-m^2/2)\).
Expanding at zero gives
\[
 \begin{aligned}
 d\,\atanh\frac{m}{d-m^2/2}
   &=m+\left(\frac{1}{2d}+\frac{1}{3d^2}\right)m^3+O(m^5),\\
 T(m)&=m-\frac{(d-2)(2d+1)}{6d^2}m^3+O(m^5).
 \end{aligned}
\]
At \(d=2\) the cubic term cancels. The identity
\(\tanh(2\atanh x)=2x/(1+x^2)\) gives the exact loss
\[
 m-T(m)=\frac{m^5}{16-4m^2+m^4}.
\]
The denominator equals \(12+(2-m^2)^2\ge13\) on \([0,1]\).
Taking inverse powers turns the leading loss into an asymptotically
constant increment. In both cases, with \(p,c\) as in \eqref{eq:critical},
\[
 m_{r+1}/m_r=1-cm_r^p+o(m_r^p),\qquad
 m_{r+1}^{-p}-m_r^{-p}=pc+o(1).
\]
Summing the second relation and dividing by \(r\) gives
\(m_r\sim(pc r)^{-1/p}\). The last expression in
\eqref{eq:iteration} has derivative \(\Delta/d\) at zero, proving
\eqref{eq:critical}. In particular, at degree three the influence is
asymptotic to \((3/\sqrt{2})r^{-1/4}\).

\emph{Nondecay.}
For \(q>1\) let
\[
 m_*=\min\!\left\{\frac12,\sqrt{\frac{3(q-1)}{2q^3}}\right\}>0 .
\]
For \(x\ge0\), integrating \(1-\tanh^2 x\ge1-x^2\) gives
\(\tanh x\ge x-x^3/3\). Since \(\atanh t\ge t\) for \(0\le t<1\),
\[
 T(m_*)\ge\tanh(qm_*)\ge
   \big(q-q^3m_*^2/3\big)m_*\ge\tfrac12(q+1)m_*>m_* .
\]
Starting from \(m_0=1\), monotonicity of \(T\) gives \(m_r\ge m_*\)
for every \(r\). By \eqref{eq:iteration}, \(D_r\ge m_r\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:gibbs}]
Root the infinite regular hypertree at a variable and let \(S_n\) be
its level-\(n\) variables. Under any Gibbs measure, conditioning on
the exterior of the levels \(0,\ldots,n-1\) gives the finite tree
law with \(S_n\) pinned. The exterior affects this law only through
those pins. Existence follows by taking a subsequential local limit
of finite tree laws with prescribed leaves. Indeed, extend each law
arbitrarily beyond its leaves and use compactness of the spin space.
For a fixed finite set the Gibbs conditional identities against
exterior cylinder events eventually hold in every such volume.
The conditional kernel depends on finitely many spins, so the
identities pass to the limit. Exterior cylinders generate the exterior
sigma-algebra. The monotone class theorem therefore extends the
identities to every exterior event.

Suppose \(a\ge\ac\). Fix a finite set \(U\) in levels at most \(s<n\).
We compare its laws under two assignments on \(S_n\) by exposing the
spins of \(U\) in a fixed order. Until the first discrepancy, the
spins already exposed are common pins. Each next pair of conditional laws
admits a coupling with disagreement probability at most \(D_{n-s}\)
by Theorem~\ref{thm:profile}. The total variation distance on \(U\)
is therefore at most \(|U|D_{n-s}\). This bound persists upon mixing
over the two boundary laws and tends to zero by
Theorem~\ref{thm:decay}. All Gibbs measures agree on every finite set.

For \(a<\ac\), we use the all-plus and all-minus leaf assignments at
even depths. The sign changes at each level, so the root magnetization
has the sign of the leaves in each sequence and magnitude at least \(m_*\).
A common subsequence gives two Gibbs limits by the preceding compactness
argument. Their root marginals differ, proving nonuniqueness.
\end{proof}

\section{Deterministic approximation of the partition function}\label{sec:count}

The field in \eqref{eq:tilt} is the message we seek. Solving an implicit
equation at every node could require several recursive calls per
iteration. A single evaluation of the same pair at the preceding depth
suffices for the tilt. We can then treat the error in this field like
an error in any field already present.

The input lists all variables, signed triples and pins. Let \(N\)
be the number of free variables. For \(a=1\) the answer is \(2^N\), and
for \(N=0\) it is the exact weight of the prescribed configuration.
Throughout the rest of the section \(N\ge1\), and \(a\) is a fixed
rational with \(\ac<a<1\).

\subsection{One precision for all levels}

The recursion depth controls the error in the final product. The grid
precision controls how much rounding contributes at each step.
We use the rational numbers
\[
 B_0=\frac{1-a}{2a},\qquad
 \lambda=\frac{1+q}{2},\qquad E_j=B_0\lambda^j .
\]
Here \(B_0\ge K\) by \(\log x\le x-1\), and \(q<\lambda<1\).
We choose first the least integer \(L\ge1\) and then the least integer
\(P\ge0\) satisfying, respectively,
\begin{equation}\label{eq:precision}
 4N\Delta E_L\le\eps,\qquad
 2^{-P}\le2a(\lambda-q)E_{L-1}.
\end{equation}
Both searches use exact rational comparisons and give
\(L,P=O_{a,\Delta}(1+\log(N/\eps))\).

Represent a finite half log odds or field \(t\) by \(R=e^{2t}\).
Only outputs of \(g\) are rounded. The rounded field \(\Rnd(t)\)
is specified by
\[
 e^{2\Rnd(t)}=2^{-P}\left\lceil 2^P R\right\rceil .
\]
Since every raw output satisfies \(-K\le t\le K\), we have
\(a\le R\le1/a\). From \(\log(1+x)\le x\) and \eqref{eq:precision},
\begin{equation}\label{eq:round}
 0\le\Rnd(t)-t\le \frac{2^{-P}}{2a}
     \le(\lambda-q)E_{j-1}\qquad(1\le j\le L).
\end{equation}
Although a rounded odds ratio can slightly exceed \(1/a\), the next
raw output lies in the same original range for all input fields.

\subsection{Evaluation rules}

Write \(I\) for the current instance and \(I_Y(t)\) for the result of
multiplying its weights by \(\exp(tY)\). Omit the extra factor for
fixed \(Y\). Denote the pair estimator by \(A_j(I;Y,Z)\) and the
literal field estimator by \(V_j(I;Y)\).

Start with \(A_0(I;Y,Z)=0\). Given \(A_j\), compute \(V_j\) exactly
on constants and pins. At a free spin \(\sigma_v\), use the instances
\(I_i\) from the split \eqref{eq:split} and set
\[
 V_j(I;\sigma_v)=\sum_{t\ \mathrm{at}\ v}t
      -\sum_{i=1}^m s_{e_i v}A_j(I_i;Y_i,Z_i).
\]
For a negative literal negate this value. For \(1\le j\le L\), the
pair rule is
\begin{equation}\label{eq:algorithm}
 \begin{aligned}
 t&=A_{j-1}(I;Y,Z),\\
 h&=V_{j-1}(I;Y),\\
 \ell&=V_{j-1}(I_Y(t);Z),\\
 A_j(I;Y,Z)&=\Rnd\big(g(h,\ell)\big).
 \end{aligned}
\end{equation}
Only the third call uses the new field. Each call depends only on
earlier terms in the order \(A_0,V_0,A_1,V_1,\ldots\). By the
incidence counts in Section~\ref{sec:compare}, every pair that occurs
is admissible.

In the odds representation the base value is \(1\), and the variable
rule uses products and reciprocals. Convert finite odds \(R\) to the
mean \((R-1)/(R+1)\) and use \(\pm1\) directly for a fixed literal.
With \(x=\tanh h\) and \(y=\tanh\ell\), the raw update is
\begin{equation}\label{eq:raw}
 e^{2g(h,\ell)}
   =\frac{1-u xy+u(x+y)}{1-u xy-u(x+y)} .
\end{equation}
The numerator and denominator are at least \(1-3u>0\). Thus rational
arithmetic and an integer ceiling implement \eqref{eq:algorithm}.
No evaluation of a logarithm or a hyperbolic function is required.

\subsection{Propagation of field errors}

As in the boundary comparison, we match fields individually at the
same variable. This lets us compare an estimated tilt with its exact
counterpart even if earlier steps have already added fields there.

\begin{lemma}[Error bound]\label{lem:error}
Compare a computed instance \(I\) to a reference instance \(I'\)
with identical triples, signs, constants and pin assignments. Match
the fields individually, allowing arbitrary real reference strengths.
Suppose each difference of strengths is at most \(E_j\) in absolute
value, where \(0\le j\le L\), and \(c(v)\le\Delta\) everywhere.
For any admissible pair, \(A_j(I;Y,Z)\) differs from the exact
reference message by at most \(E_j\). For a free variable \(v\),
\(V_j(I;\sigma_v)\) differs from the reference half log odds by
at most \(c(v)E_j\). Fixed entries agree exactly.
\end{lemma}

\begin{proof}
At \(j=0\) the pair bound is \(|M|\le K\le B_0\). At every level,
once the pair bound is known, the variable bound follows by summing
the \(n(v)\) field errors and \(\deg(v)\) message errors in
\eqref{eq:split}. Each deleted pair meets \eqref{eq:budget}.

For the pair step at level \(j\ge1\), let \(M'\) be the exact message
in \(I'\). All inherited errors are at most \(E_j\le E_{j-1}\).
By the preceding pair bound the first line of \eqref{eq:algorithm}
gives \(|t-M'|\le E_{j-1}\). Thus the extra field in \(I_Y(t)\)
can be matched with the exact tilt in \(I'_Y(M')\) at level \(j-1\).
For the first variable call we have \(c(y)\le d\) at the variable of
\(Y\) in \(I\). For the second we still have \(c(z)\le d\) at the
variable of \(Z\) in \(I_Y(t)\), since the new field is at a different
variable. Hence both input displacements from the exact pair in
\eqref{eq:tilt} are at most \(d E_{j-1}\), with zero displacement for
fixed entries.

Here \(q<1\) implies \(u<1/(2d)\le1/4\). Lemma~\ref{lem:modulus}
bounds the raw error in terms of the larger input displacement,
giving \(2ud E_{j-1}=q E_{j-1}\) as an upper bound. The second
variable estimate already includes the tilt error. Rounding by
\eqref{eq:round} gives a total error at most
\(qE_{j-1}+(\lambda-q)E_{j-1}=E_j\). This completes the induction.
\end{proof}

\subsection{Self-reduction and bit complexity}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Order the free spins as \(v_1,\ldots,v_N\). Let \(p_i\) be the
conditional probability of plus at \(v_i\) with the given pins and
the first \(i-1\) spins pinned plus. In this instance, use \(V_L\)
to obtain odds \(R_i\) and put \(\widehat p_i=R_i/(1+R_i)\).
Let \(w_+\) be the exact weight of the prescribed assignment extended
by plus on all free spins. By the chain rule,
\[
 \prod_{i=1}^N p_i=\frac{w_+}{Z^\tau},\qquad
 \widehat Z=\frac{w_+}{\prod_{i=1}^N\widehat p_i}.
\]
All quantities are positive. The derivative of
\(\log((1+\tanh h)/2)\) is \(1-\tanh h\in[0,2]\).
Lemma~\ref{lem:error} applied with identical initial instances gives
\[
 \left|\log\frac{\widehat Z}{Z^\tau}\right|
 \le\sum_{i=1}^N|\log\widehat p_i-\log p_i|
 \le2N\Delta E_L\le\eps/2 .
\]
Since \(\log(1+\eps)\ge\eps/2\) and
\(e^{-\eps/2}\ge1-\eps\) for \(0<\eps<1\), the claimed relative
error follows.

After expanding its two variable calls, a pair at level \(j\ge1\)
has at most \(1+2\Delta\) predecessor pairs at level \(j-1\).
The first of these supplies the tilt. A root has at most \(\Delta\)
level-\(L\) pairs. Over the entire reduction the number of pair
calls is at most
\[
 N\Delta\sum_{i=0}^L(1+2\Delta)^i
   =O_\Delta\big(N(1+2\Delta)^L\big).
\]
For fixed \(a,\Delta\), the depth factor is
\(O_{a,\Delta}((N/\eps)^{\log(1+2\Delta)/\log(1/\lambda)})\).
The exponent can grow as \(a\) decreases to \(\ac\).

At a fixed precision, rounding after each pair evaluation bounds the
size of a stored field independently of the recursion depth. Copying
the lists for deletion and substitution takes polynomial time per call.
Each variable has at most \(\Delta\) fields. A stored field uses
rounded odds in \([a,1/a+1]\) or their reciprocal, with
numerator and denominator of \(O_a(P+1)\) bits. A variable product
contains at most \(\Delta\) rational factors in total. Forming the
means, evaluating \eqref{eq:raw} and taking the ceiling use a bounded
number of operations on \(O_{a,\Delta}(P+1)\)-bit integers.
The final products and quotient have bit length
\(O_{a,\Delta}(N(P+1)+|E|+1)\), including the exact weight \(w_+\).
The search in \eqref{eq:precision} uses powers of a fixed rational
with bit length linear in the exponent, together with the input
encoding of \(\eps\). These bounds give polynomial bit complexity.
\end{proof}

\section{Scope of the computational checks}\label{sec:verification}

The companion program \texttt{verify.py} checks polynomial identities
for the tilt, the cross product in Lemma~\ref{lem:modulus} and the
critical expansion. As an independent coefficient check for
\(2\le d\le59\), it takes the odd and even parts of
\((2d-m^2+2m)^d\). Their ratio is the critical \(T(m)\) by
\eqref{eq:iteration}. The program checks the cubic coefficient throughout
this range and the quintic loss at \(d=2\).

The program tests \(1{,}275\) combinations of two-spin tables and
penalties using exact rational arithmetic. It also checks the
oscillation bound in \(2{,}752\) rational tests and verifies \(24\) tree
equalities at depths one and two. On one eight-variable linear
instance, spin reversals and simultaneous reversal of all signs in a
clause partition the \(32{,}768\) signings into eight classes. The
program checks that these classes exhaust the signings and enumerates
pin assignments for one representative of each. A further \(192\)
comparisons vary fields and distant pins simultaneously while keeping
a common pin adjacent to both queried variables.

The program compares its output with exact enumeration in \(20\)
end-to-end tests, \(12\) of which incur nonzero rounding error
(alongside three deep-stack evaluations at depths \(540\), \(680\),
and \(5466\)). Separate tests perturb the reference fields. The implementation stores
pending calls on an explicit stack, including
the predecessor evaluations in \eqref{eq:algorithm}. Floating-point
iterations serve only as diagnostics. The proofs above establish the
uniform inequalities, the induction on arbitrary instances, the
limiting statements and the running-time bounds.

\section*{Formalization}
The accompanying archive \texttt{signed-soft-nae-3sat-fptas-lean4.tar.gz}
formalizes the nine numbered results in Lean~4.35.0 with Mathlib.
The root module \texttt{SoftNAE.lean} imports the proofs of
Theorems~\ref{thm:profile}, \ref{thm:decay}, and~\ref{thm:count},
Corollary~\ref{cor:gibbs}, and all five lemmas. Unnumbered remarks
remain outside Lean, and no Lean proof depends on \texttt{verify.py}.

For Theorem~\ref{thm:count}, the executable evaluator
\texttt{SoftNAE.Count.evaluate} uses explicit rational arithmetic
without \texttt{Classical.choice}. For a fixed degree and penalty,
the formal proof selects sufficient depth and precision from the
binary length of \(N\lceil1/\eps\rceil\). These values can exceed
the minima used above. The theorem \texttt{SoftNAE.Count.count} proves
the relative error bound and polynomial bit cost in a list-based model.

For Corollary~\ref{cor:gibbs}, \texttt{SoftNAE.Hypertree.gibbs}
formulates the Gibbs condition on the full configuration space
through cylinder probabilities. For two assignments that agree on
the outer layer of a ball, cross multiplication relates their
probabilities to their finite Boltzmann weights without dividing by
the probability of a boundary event.

The archive records checks by \texttt{leanchecker},
\texttt{leanchecker-paranoid}, and \texttt{nanoda\_bin}.
The proofs use only the standard foundational axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}